\documentclass{amsart}
\usepackage[left=2cm, right=2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage{amsfonts, amsthm, amssymb, mathtools, etoolbox}

\usepackage{tikz, tikz-cd}
\usepackage{xcolor, array}
\usepackage[colorlinks=true, urlcolor=blue, linkcolor=blue, citecolor=blue]{hyperref}
\usepackage{cleveref}
\usepackage{bookmark}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\hypersetup{pdftitle={Lattice-ordered pregroups are distributive},
  pdfauthor={Ryuya Hora},pdfsubject={Ordered monoids and distributive lattices}}

\title{Lattice-ordered pregroups are distributive}
\author{Ryuya Hora}
\address{ZEN University, Tokyo, Japan}
\date{December 29, 2026}
\thanks{This work was supported by JSPS KAKENHI Grant Number JP26K24500.}
\thanks{Ryuya Hora selected the problem and supplied references.
The proof, the Lean formalization and the text were generated by AI}

\begin{document}
\begin{abstract}
We prove that the lattice reduct of every lattice-ordered pregroup is distributive.
For an element $x$ with right adjoint $x^r$, we first show that the join of $1\wedge x$ and $1\wedge x^r$ is $1$.
The proof uses the left adjoint of this join.
We then show how the one-variable identity gives the full distributive law.
A Lean formalization is included.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

In a lattice-ordered group, we can move any element to the unit by multiplying by its inverse.
What can we do if we have two adjoints in place of the inverse?

A \emph{lattice-ordered pregroup}, or \emph{$\ell$-pregroup}, is a lattice $P$ with a monoid structure $(P,\cdot,1)$ whose multiplication is order-preserving in each variable.
Each $x\in P$ has a left adjoint $x^\ell$ and a right adjoint $x^r$, so that
\begin{equation}\label{eq:adj}
 x^\ell x\le 1\le xx^\ell,\qquad xx^r\le 1\le x^r x.
\end{equation}
Write $L_x(a)=xa$ and $R_x(a)=ax$.
By~\eqref{eq:adj}, we have
\[
 L_{x^\ell}\dashv L_x\dashv L_{x^r},
 \qquad R_{x^r}\dashv R_x\dashv R_{x^\ell}.
\]
For example, $xa\le b$ implies $a\le x^r xa\le x^r b$, and $a\le x^r b$ implies $xa\le xx^r b\le b$.
Thus left and right multiplication preserve both binary joins and binary meets.

Galatos and Jipsen~\cite[Theorem~9]{GJ} proved distributivity under the assumption that for some fixed $n\ge 1$ the $n$-fold left and right adjoints agree for all $x$.
Galatos, Jipsen, Kinyon and P\v{r}enosil~\cite[Theorem~2.6]{GJKP} proved semidistributivity in general.
Galatos and Gallardo~\cite{GGT,GG} and Santschi~\cite{S} ask whether every $\ell$-pregroup is distributive.
We give an affirmative answer.

\begin{theorem}\label{thm:main}
In every $\ell$-pregroup, for all $x,y,z$ we have
\[
 x\wedge(y\vee z)=(x\wedge y)\vee(x\wedge z).
\]
\end{theorem}

Just after Theorem~9 of~\cite{GJ}, Galatos and Jipsen also asked whether
\[
 (1\vee x)\wedge(1\vee x^\ell)=1.
\]
We use the equivalent identity
\begin{equation}\label{eq:unary}
 (1\wedge x)\vee(1\wedge x^r)=1.
\end{equation}
Indeed, the two adjoint operations are mutually inverse order-reversing bijections.
Applying the left adjoint to~\eqref{eq:unary} gives their identity.
To see the order reversal, if $x\le y$, then $y^\ell x\le 1$, so $y^\ell\le y^\ell xx^\ell\le x^\ell$.
Right adjoints reverse the order by the same argument, and uniqueness of adjoints gives $(x^r)^\ell=x=(x^\ell)^r$.

We know that $1\le x\vee x^r$ by~\cite[Corollary~2.13]{GJKP} applied to $x^r$.
Equation~\eqref{eq:unary} says that we may first take the meet of each term with $1$.

Why should~\eqref{eq:unary} help?
Suppose $1\le x\vee y$.
If $p=1\wedge x^r$, then $xp\le x$ and $xp\le xx^r\le1$.
Hence
\begin{equation}\label{eq:cut}
 p\le (x\vee y)p=xp\vee yp\le (1\wedge x)\vee y.
\end{equation}
Taking the join of both sides with $1\wedge x$ gives $1\le(1\wedge x)\vee y$ by~\eqref{eq:unary}.
Thus we can replace $x$ by $1\wedge x$ and then do the same for $y$.
We prove~\eqref{eq:unary} in Section~\ref{sec:unit} and pass from the unit to any element in Section~\ref{sec:general}.

\section{The join of the two lower parts}\label{sec:unit}

For $x\in P$, put $D_x=1\wedge x$ and $U_x=1\vee x$.
We use the factorization of Galatos and Jipsen~\cite[Lemma~1]{GJ},
\begin{equation}\label{eq:factor}
 D_x U_x=x=U_x D_x.
\end{equation}
We recall the proof.
Expanding the same product in two ways gives
\[
 D_x U_x=D_x\vee D_x x\le x,\qquad
 D_x U_x=U_x\wedge xU_x\ge x.
\]
Reversing the order of multiplication gives the other equality.

\begin{lemma}\label{lem:transfer}
If $1\le t\le U_x$ and $tD_x\le 1$, then $D_x t=D_x$.
\end{lemma}

\begin{proof}
First, $tD_x\le U_x D_x=x$.
Together with $tD_x\le1$ and $t\ge1$, this gives $tD_x=D_x$.
It follows that
\[
 tx=tD_x U_x=D_x U_x=x,\qquad
 t\wedge x=t\wedge tx=tD_x=D_x.
\]
Now $D_x t\le t$ and $D_x t\le D_x U_x=x$.
Thus $D_x t\le t\wedge x=D_x$, and $D_x t\ge D_x$ since $t\ge1$.
\end{proof}

\begin{proposition}\label{prop:unit}
For every $x\in P$, we have $D_x\vee D_{x^r}=1$.
\end{proposition}

\begin{proof}
Set $d=D_x\vee D_{x^r}$ and take its left adjoint $t=d^\ell$.
Since $d\le1$, we have
\[
 tD_x\le td\le1,\qquad tD_{x^r}\le td\le1,\qquad 1\le dt\le t.
\]
It suffices to show that $dt=d$.
We will apply Lemma~\ref{lem:transfer} to the two terms of $d$ in turn.
The bound on $t$ for the second application will come from the first.

Since $1\le x^r x$, we have
\begin{align}
 D_{x^r} U_x &= U_x\wedge(x^r\vee x^r x)\ge 1,\label{eq:first}\\
 U_{x^r} D_x &= U_{x^r}\wedge(x\vee x^r x)\ge 1.\label{eq:second}
\end{align}
By~\eqref{eq:first}, $t\le tD_{x^r} U_x\le U_x$.
Lemma~\ref{lem:transfer} gives $D_x t=D_x$.
Using this equality in~\eqref{eq:second}, we obtain
\[
 t\le U_{x^r} D_x t=U_{x^r} D_x\le U_{x^r}.
\]
Lemma~\ref{lem:transfer}, now applied to $x^r$, gives $D_{x^r}t=D_{x^r}$.
We conclude that
\[
 1\le dt=D_x t\vee D_{x^r}t=D_x\vee D_{x^r}=d\le1.\qedhere
\]
\end{proof}

\section{From the unit to an arbitrary element}\label{sec:general}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By~\eqref{eq:cut} and Proposition~\ref{prop:unit}, if $1\le u\vee v$, then
\[
 1=D_u\vee D_{u^r}\le D_u\vee v.
\]
Interchanging the two terms and applying the same implication again gives
\begin{equation}\label{eq:cover}
 1\le u\vee v\quad\Longrightarrow\quad 1=D_u\vee D_v.
\end{equation}

Let $a=x\wedge(y\vee z)$.
The two inequalities for the right adjoint of $a$ have different roles.
First, $1\le a^r a$ gives
\[
 1\le a^r a\le a^r(y\vee z)=a^r y\vee a^r z.
\]
Apply~\eqref{eq:cover} and multiply on the left by $a$.
Now $aa^r\le1$ and $a\le x$ give
\begin{align*}
 a&=a(D_{a^r y}\vee D_{a^r z})\\
  &=(a\wedge aa^r y)\vee(a\wedge aa^r z)\\
  &\le (x\wedge y)\vee(x\wedge z).
\end{align*}
The reverse inequality holds in every lattice.
\end{proof}

\subsection*{Lean formalization}
The ancillary file \texttt{anc/LPregroupDistributivity.lean} imports only \texttt{Init}.
In the namespace \texttt{LPregroup}, the class \texttt{Laws} gives the definition in Section~\ref{sec:intro}.
The operations \texttt{min} and \texttt{max} are specified by the universal properties of meet and join.
The declarations \texttt{transfer}, \texttt{unary} and \texttt{distributivity} correspond to Lemma~\ref{lem:transfer}, Proposition~\ref{prop:unit} and Theorem~\ref{thm:main}, respectively.
The supplied \texttt{lean-toolchain} selects Lean 4.37.1.
With Elan installed, the proof can be checked in \texttt{anc/} by running
\begin{verbatim}
lean LPregroupDistributivity.lean
\end{verbatim}
The final command in the file prints the axioms used by the proof.

\end{document}